\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm,top=24mm,bottom=25mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,graphicx,xcolor,fancyhdr,microtype}
\usepackage{hyperref}
\input{glyphtounicode}
\pdftrailerid{}
\definecolor{ink}{HTML}{183342}\definecolor{ocean}{HTML}{006C65}
\definecolor{oxide}{HTML}{A44426}\definecolor{muted}{HTML}{476372}
\definecolor{pale}{HTML}{E8F4F1}
\hypersetup{colorlinks,linkcolor=ocean,citecolor=ocean,urlcolor=ocean,pdfauthor={Daniel Kanaan},
pdftitle={Sharp bounds for the angular defect of a pyramid with a prescribed number of sides}}
\newcommand{\rubrique}{CONVEX GEOMETRY}
\newcommand{\sct}[1]{\par\addvspace{4pt}{\color{ocean}\fontsize{15}{18}\selectfont\sffamily\bfseries #1\par}\nobreak}
\newcommand{\st}[1]{\par\addvspace{6pt}{\color{oxide}\sffamily\bfseries #1\par}\nobreak}
\newcommand{\boxe}[1]{\par\begingroup\setlength{\fboxsep}{10pt}\noindent\colorbox{pale}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep}\color{ink}#1\end{minipage}}\par\endgroup}
\newcounter{secpage}\newcommand{\pg}[1]{\newpage\stepcounter{secpage}\pdfbookmark[1]{#1}{s\arabic{secpage}}\sct{#1}}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\arsinh}{arsinh}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\area}{area}
\newcommand{\done}{\hfill\(\square\)}
\newcommand{\prooftext}{\textit{Proof.}\enspace}
\newcommand{\figcap}[1]{\par{\small\color{muted}#1\par}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\lean}[1]{\texttt{\small\detokenize{#1}}}
\begin{document}
\pdfbookmark[1]{Main theorem}{start}
{\color{ink}\raggedright\fontsize{21}{25}\selectfont\bfseries Sharp bounds for the angular defect of a pyramid with a prescribed number of sides\par}
{\sffamily\color{oxide}\bfseries Daniel Kanaan\enspace\textperiodcentered\enspace Independent research\par}
\st{Abstract}
Consider a convex pyramid whose apex projects to the interior of its base. Its angular defect at the apex has a quadratic approximation in the height. How accurate is it if the base can change shape? We determine the sharp relative bounds in terms of the height divided by the distance from the projected apex to the boundary. Both constants remain optimal with any prescribed number of sides, even three. The upper bound follows by projecting an integral onto a diameter and optimizing a weighted segment average. Two different degenerations of polar triangles give sharpness. A Lean formalization starts with finitely many half-planes and evaluates the defect using the lateral face angles.
\sct{1. The sharp constants}
Let $B\subset\R^2$ be a convex polygon with $0\in\operatorname{int} B$. The apex $Q=(0,0,h)$ lies above this marked point, with $h>0$. Write
\[
 r=\operatorname{dist}(0,\partial B),\qquad
 E=B^\circ=\{u:\inner{u}{b}\le 1\text{ for every }b\in B\},\qquad A=\area(E).
\]
Here $r$ is measured from the prescribed foot. Allowing the centre to move can give a larger inradius. Let $\theta_i$ be the angles at $Q$ in the lateral faces, in radians. Put
\[
 T=2\pi-\sum_{i=1}^{n}\theta_i,\qquad
 M=\frac{T}{Ah^2},\qquad x=\frac hr,\qquad S=\sqrt{1+x^2}.
\]
\boxe{\textbf{Theorem 1.} Fix $n\ge 3$ and $x>0$. Let $\mathcal V_n(x)$ be the set of values of $M$ for bounded intersections of finitely many closed half-planes as above, with exactly $n$ geometric sides and $h/r=x$. Define
\[
 L(x)=\frac{2}{S(1+S)},\qquad H(x)=\sech^3\!\left(\frac{\arsinh x}{3}\right).
\]
Then $\mathcal V_n(x)\subseteq (L(x),H(x))$, with infimum $L(x)$ and supremum $H(x)$. Each endpoint can be approached separately. Neither is attained.}
A geometric side is a maximal straight boundary segment of positive length. Repeating an inequality or subdividing a side leaves the theorem unchanged.

For instance, if $h$ is one tenth of $r$, then $0.00165<1-M<0.00744$. Thus the quadratic approximation overestimates the angular defect by less than $0.744\%$ of $Ah^2$, even with no control over the aspect ratio of the polygon.

\pg{2. What the normalization changes}
The area of the normal image at a convex vertex equals its angular defect. This classical fact is treated, for example, by Banchoff and G\"unther \cite{bg} and Izmestiev \cite{iz}. We give a calculation using the actual faces in Section 3, since this also specifies how the geometric inputs enter the formal proof.

Write $K=rE$. This polygon lies in the closed unit disc and meets its boundary. We will obtain
\begin{equation}
 M=\frac{1}{\area(K)}\int_K f_x(z)\dd z,\qquad
 f_x(z)=(1+x^2\norm{z}^2)^{-3/2}. \label{eq:mean}
\end{equation}
The radius is prescribed and the area can vary. This distinction matters even for triangles. Compressing an equilateral triangle in one coordinate can decrease its integral while increasing its mean. Section 6 gives concrete values.

\st{Comparison with earlier work}
Sakata \cite[Section 2.1 and Theorem 3.3]{sakata} gives the solid-angle kernel and a disc comparison for the maximum over observation points at fixed height and prescribed area. The solid angle subtended by $E$ at height $1/h$ is exactly $T$. The Jacobian of the central projection is also familiar in spherical convex geometry \cite{besau}. In the probabilistic normalization of the bivariate projective Cauchy law \cite[equations (3) and (10)]{cauchy}, the mass of $hE$ is $T/(2\pi)$.

Herburt and Sakata \cite{hs} study power moments of convex polygons in a disc, including a comparison of mean chord lengths. The power kernel is described in Sakata's research report \cite{kaken}. Our objective in \eqref{eq:mean} is a ratio with the polygon's own area in the denominator. Our comparison with \cite{hs} is based on the published abstract and the report. We make no claim of bibliographic priority.

Hong \cite{hong} compares the solid angles of two simplicial cones with matched absolute determinants and agreement in all but one generator angle. Here we compare a single normal image with the planar area of its slope domain. The reconstruction problem in \cite{kanaan} also has different data. We estimate the local error of a height expansion for a given pyramid.

\st{Proof strategy}
The centre of the unit disc gives a lower comparison by radial integration. To obtain the upper comparison, we move the starting point to a point of $K$ on the unit circle. Projecting each segment onto the line through this point and the origin gives one scalar optimization problem. Its maximizing endpoint determines the thin triangles at the upper limit. At the lower limit the thin triangles have a different shape. Finally we insert genuine sides while keeping both $r$ and $h$ unchanged.

\pg{3. From half-planes to the face angles}
\st{3.1. The marked polygon}
After dividing by the positive offsets, write the constraints as
$\inner{v}{w}\le1$ for $v$ in a finite set $V$ of nonzero vectors. We call a constraint active if it has a contact point where every other constraint is strict. We may discard repeated constraints and then delete redundant ones. Indeed, if deleting $v$ enlarges the intersection, a point $w$ in the enlargement violates $\inner{v}{w}\le1$. Then $w/\inner{v}{w}$ witnesses activity. This procedure terminates and preserves $B$.

An active constraint contains a short boundary segment about its strict contact point. Conversely, at the midpoint of any side some constraint is tight. By linearity it is tight at both ends. Consequently the remaining constraints correspond bijectively to the geometric sides.

For clarity, $E=\conv V$. Boundedness puts $0$ in the interior of $\conv V$, since a separating line through $0$ would otherwise yield an unbounded ray in $B$. The polar identity now follows by separating any $u\notin\conv V$ from $\conv V$ and scaling the separating functional to have maximum $1$ there. Each active $v$ is an exposed vertex of $E$. The distance from $0$ to the nearest supporting line gives
\[
 R=\max_{v\in V}\norm v,\qquad r=1/R,\qquad K=rE.
\]
Conversely, any convex polygon $K$ with $0$ interior and maximum norm $1$ gives $B=K^\circ$ with $r=1$. The vertices of $K$ give exactly the sides of $B$ by the same separation argument.

\st{3.2. Ordering the vertices}
List the active vectors counterclockwise about the origin. Successive angular gaps belong to $(0,\pi)$ since $0$ is interior. The line containing each successive edge of $E$ has a unique equation $\inner{u}{P}=1$ with $E$ in the corresponding lower half-plane. Its normal $P$ lies in $B$ and is the intersection of the two consecutive constraints. Every vertex of $B$ occurs in this way, as the convex hull of its tight constraint vectors is an edge of $E$. This gives the entire oriented cycle, up to cyclic shift. Equivalently, one can orient the boundary of $B$ with the interior to its left and take its successive vertices $P_i$. Their directions also run once around $0$ with gaps in $(0,\pi)$.

\st{3.3. The normal image}
A nonzero outward normal $(u,s)$ at $Q$ satisfies $\inner{u}{b}\le hs$ for every $b\in B$. Thus $hs\ge r\norm u$ and $s>0$. Unit normals are precisely
\[
 N(z)=\frac{(z,1)}{\sqrt{1+\norm z^2}},\qquad z\in hE .
\]
With $q=1+\norm z^2$, the Gram matrix of this chart is $I/q-zz^\top/q^2$, of determinant $q^{-3}$. Its area element is $q^{-3/2}\dd z$.

\pg{3.4. A sector calculation with the correct angle branch}
We prove directly that
\begin{equation}
 \int_{hE}(1+\norm z^2)^{-3/2}\dd z
 =2\pi-\sum_i\theta_i. \label{eq:face}
\end{equation}
Write $P_i=(h/d_i)n_i$ with $n_i$ unit and $d_i>0$. The side of $hE$ corresponding to $P_i$ is given by $z=d_i n_i+y n_i^\perp$, where the perpendicular is a positive quarter turn and $u_i\le y\le v_i$. The order of the sides follows from the polarity argument above. Each ray from $0$ meets the boundary exactly once.

Take the sectors swept out by the sides, omitting shared rays of area zero. On the $i$th sector the map $(t,y)\mapsto t(d_i n_i+y n_i^\perp)$ has Jacobian $d_i t$ for $0<t<1$. Writing $d=d_i$ and $Z=\sqrt{1+d^2+y^2}$ gives
\[
 \int_0^1\frac{d\, t}{(1+t^2(d^2+y^2))^{3/2}}\dd t
 =\frac{d}{Z(1+Z)}
 =\frac{\mathrm d}{\mathrm dy}\left(\arctan\frac yd-\arctan\frac{y}{dZ}\right).
\]
The increments of the first arctangent sum to $2\pi$, the total change of the lifted polar angle along the boundary.

\st{At a common endpoint}
Let $j$ follow $i$ and let $\varphi\in(0,\pi)$ be the angle from $n_i$ to $n_j$. At their common endpoint $z$, put $y_i=v_i$, $y_j=u_j$ and $Z=\sqrt{1+\norm z^2}$. Solving the two linear equations gives
\[
 y_i=\frac{d_j-d_i\cos\varphi}{\sin\varphi},\qquad
 y_j=\frac{d_j\cos\varphi-d_i}{\sin\varphi}.
\]
For $\beta_k=\arctan(y_k/(d_kZ))$, the inequality
\[
 d_j y_i-d_i y_j=
 \frac{(d_i-d_j)^2+2d_i d_j(1-\cos\varphi)}{\sin\varphi}>0
\]
implies $0<\beta_i-\beta_j<\pi$. Using $d_k^2+y_k^2=\norm z^2$ and $d_i d_j+y_i y_j=\norm z^2\cos\varphi$, we obtain
\[
 \cos(\beta_i-\beta_j)
 =\frac{d_i d_j+\cos\varphi}{\sqrt{1+d_i^2}\sqrt{1+d_j^2}} .
\]
This is the cosine of the angle between $(P_i,-h)$ and $(P_j,-h)$. The branch just established gives $\beta_i-\beta_j=\theta_i$. Summing the endpoint terms proves \eqref{eq:face}. Since $hE=xK$ and $Ah^2=x^2\area(K)$, rescaling gives \eqref{eq:mean}.\done

\pg{4. A radial comparison and the lower bound}
\st{4.1. Weighted segments}
Let $C$ be a compact planar set of positive area, star-shaped with respect to $v\in C$. For continuous $g$ on $C$, define
\[
 D_t(z)=(1-t)v+tz,\qquad F(z)=\int_0^1 2t\,g(D_t(z))\dd t .
\]
\textbf{Lemma 2.} If $F\ge0$ on $C$, then $\int_C g\ge0$.

\prooftext For $0<s<1$, $D_s(C)\subseteq C$. Subtract the integral of $F$ over $D_s(C)$ from its integral over $C$. The Jacobian of $D_s$ is $s^2$. Since $D_tD_s=D_{ts}$, substitution and Fubini give
\[
 0\le \int_C \big(F(z)-s^2F(D_s(z))\big)\dd z
   = \int_s^1 2t\left(\int_C g(D_t(z))\dd z\right)\dd t .
\]
If $\int_Cg<0$, uniform continuity makes the inner integral negative for $t$ sufficiently close to $1$, a contradiction.\done

The weight $2t$ is classical. For $X$ uniform on $C$ and a Borel set $D$, the function
\[
 t^2\Pr(X-v\in D/t)=\frac{\area(D\cap t(C-v))}{\area(C)}
\]
is nondecreasing for $t>0$. The representation of $2$-unimodal laws by mixtures on rays \cite{olshen,dh,vp} gives $X$ in distribution as $v+\sqrt{U}(Y-v)$, for an independent uniform $U$ on $[0,1]$. Closedness of $C$ forces $Y\in C$ almost surely. The proof above avoids invoking the representation theorem.

\st{4.2. Strictness at the lower end}
Write $\rho(\omega)$ for the radial function of $K$ in direction $\omega\in S^1$. It is continuous and positive, and $\rho\le1$. For $b>0$, substitution gives
\[
 \int_0^1 2t(1+b^2t^2)^{-3/2}\dd t
 =\frac{2}{b^2}\left(1-\frac{1}{\sqrt{1+b^2}}\right)=L(b).
\]
Polar integration therefore expresses $M$ as the average of $L(x\rho(\omega))$ with weights $\rho(\omega)^2\dd\omega$. Since $L$ decreases strictly and a polygon cannot coincide with the disc, $\rho<1$ on a nonempty open arc. Its weight is positive, so $M>L(x)$. This calculation also explains why the disc would give equality in a larger class.

\pg{5. Projection from a point of maximum norm}
Choose $e\in K$ of norm $1$. Set
\[
 p(z)=(1+x^2\inner{z}{e}^2)^{-3/2}.
\]
Then $f_x(z)\le p(z)$ with strict inequality off the line $\R e$. This line has area zero, so the mean of $f_x$ is strictly less than that of $p$.

\st{5.1. A weighted integral on a diameter}
On the segment from $e$ to $z$, let $a=-\inner{z}{e}\in[-1,1]$. The projected coordinate is $y(t)=1-(1+a)t$. Put $Z_t=\sqrt{1+x^2y(t)^2}$ and $Z=Z_1$. The weighted average is
\begin{equation}
 J(x,a)=\int_0^1\frac{2t}{Z_t^3}\dd t
 =\frac{2}{Z(SZ+1-x^2a)}. \label{eq:J}
\end{equation}
Indeed, for $a>-1$ the substitution $y=y(t)$ gives the primitive
\[
 \frac{2}{(1+a)^2}\,\frac{y+x^{-2}}{\sqrt{1+x^2y^2}}
 \quad\text{for}\quad\frac{2(1-y)}{(1+a)^2(1+x^2y^2)^{3/2}} .
\]
Evaluating from $-a$ to $1$ yields $2(SZ-1+x^2a)/(x^2(1+a)^2Z)$. Use
$S^2Z^2-(1-x^2a)^2=x^2(1+a)^2$ to obtain \eqref{eq:J}. At $a=-1$ both expressions in \eqref{eq:J} equal $S^{-3}$.

\st{5.2. The optimizing endpoint}
Write $U=\arsinh x$ and $W=\arsinh(ax)$. Then $SZ-x^2a=\cosh(U-W)$ and hence
\[
 J(x,a)^{-1}=\cosh W\cosh^2\!\left(\frac{U-W}{2}\right).
\]
Since $(\log\cosh)''=\sech^2>0$, convexity applied to the three arguments $W,(U-W)/2,(U-W)/2$ shows that this product is at least $\cosh^3(U/3)$. Equality holds precisely when $W=U/3$, corresponding to
\begin{equation}
 \alpha=\frac{\sinh(U/3)}{x}\in(0,1),\qquad 3\alpha+4x^2\alpha^3=1 . \label{eq:alpha}
\end{equation}
The equation follows from the triple-angle identity for $\sinh$.

Lemma 2 with $C=K$, $v=e$ and $g=H(x)-p$ now applies because $H(x)-J(x,a)\ge0$ at every endpoint. The mean of $p$ is at most $H(x)$. The strict projection inequality gives $M<H(x)$.\done

\pg{6. Two different limits of triangles}
Consider the triangle $K$ with vertices $(a,0),(b,c),(b,-c)$ where $a>0>b$ and $c>0$. We choose the parameters so the maximum norm is $1$. The origin lies strictly inside. Thus the base $B=K^\circ$ is a triangle and taking $h=x$ fixes the desired ratio. With
\[
 z(t,u)=(a(1-t)+bt,ctu),\qquad 0\le t\le1,\quad -1\le u\le1,
\]
the absolute Jacobian determinant is $c(a-b)t$ and the area is $c(a-b)$. Therefore the probability element for the mean is $t\dd t\dd u$.

\st{Approaching the infimum}
Take $a=\delta$, $b=-\sqrt{1-\delta^2}$ and $c=\delta$ with $0<\delta<1$. As $\delta\downarrow0$, $z(t,u)$ converges uniformly to $(-t,0)$. Thus $M$ tends to $\int_0^1 2t(1+x^2t^2)^{-3/2}\dd t=L(x)$.

\st{Approaching the supremum}
Take $a=1$, $b=-\alpha$ as in \eqref{eq:alpha} and $0<c=\varepsilon<\sqrt{1-\alpha^2}$. The projected mean equals $J(x,\alpha)=H(x)$. Since $s\mapsto (1+x^2s)^{-3/2}$ has derivative bounded in absolute value by $3x^2/2$ on $[0,\infty)$, the transverse coordinate gives
\[
 0<H(x)-M\le \tfrac32 x^2\varepsilon^2 .
\]
Both limiting segments are degenerate. All approximating triangles are admissible.\done

\includegraphics[width=\linewidth]{polars.pdf}
\figcap{\textbf{Figure 1.} Normalized polar triangles for $x=1$. The marked point is the origin. From left to right, $\delta=0.02$, the equilateral triangle, its vertical compression by a factor of four, and $\varepsilon=0.035$. Values are rounded.}

\st{Checking the illustration}
Write $q(t)=1+x^2(a(1-t)+bt)^2$. Integrating first in $u$ gives
\[
 M=2\int_0^1\frac{t\dd t}{q(t)\sqrt{q(t)+x^2c^2t^2}} .
\]
For the middle pair, $(a,b)=(1,-1/2)$ and $c$ changes from $\sqrt3/2$ to $\sqrt3/8$. The integral of $f_1$ drops from $0.96672$ to $0.27614$, while its mean rises from $0.74418$ to $0.85029$.

\pg{7. Adding sides without changing the ratio}
\textbf{Lemma 3.} Let an admissible base have $m$ geometric sides. For every $\eta>0$ there is an admissible base with $m+1$ geometric sides, the same $h$ and $r$, and a normalized defect $M'$ with $|M'-M|<\eta$.

\prooftext Use the irredundant set $V$ of Section 3 and choose $v\in V$ with $\norm v=R$. Take a new vector $z$ on the circle of radius $R$, distinct from the old vectors and arbitrarily close to $v$. Intersect $B$ with $\inner{z}{w}\le1$ to form $B'$.

\st{Every side survives}
For each $u\in V\setminus\{v\}$ fix a strict contact point $w_u$ for $u$. In particular $\inner{v}{w_u}<1$. Finiteness and continuity ensure $\inner{z}{w_u}<1$ simultaneously for all these points when $z$ is sufficiently close to $v$. The vectors $v$ and $z$ have strict contact points $v/R^2$ and $z/R^2$, respectively. Indeed, for any other vector of norm at most $R$ the corresponding scalar product is strictly less than $1$ by the equality criterion in Cauchy--Schwarz. Thus $B'$ has exactly $m+1$ sides. It is bounded, contains the disc of radius $r$ and retains the original contact at distance $r$.

\st{Controlling the mean}
Choose $D>0$ with $\norm w\le D$ on $B$, and put $\lambda=\sqrt{1+\eta/2}$. Impose the further condition $\norm{z-v}<(\lambda-1)/D$. For $w\in B$ this gives
\[
 \inner{z}{w}\le1+D\norm{z-v}\le\lambda .
\]
Consequently $\lambda^{-1}B\subseteq B'\subseteq B$ and, by polarity,
\[
 E\subseteq E'\subseteq\lambda E,\qquad A\le A'\le\lambda^2 A .
\]
By \eqref{eq:mean} after rescaling, $AM$ is the integral of $f_h$ over $E$. Integrating $0\le f_h\le1$ over the added region yields $0\le A'M'-AM\le A'-A$. Subtracting $(A'-A)M$ and using $0<M<1$ gives
\[
 A'|M'-M|\le A'-A\le \tfrac{\eta}{2} A .
\]
This proves the lemma.\done

\st{Completion of Theorem 1}
For any tolerance $\tau>0$, first choose a triangle within $\tau/2$ of the desired endpoint by Section 6. If $n>3$, apply Lemma 3 exactly $n-3$ times with tolerance $\tau/(2(n-3))$ each time. The resulting base has precisely $n$ sides and its mean is within $\tau$ of the endpoint. Sections 4 and 5 give strict bounds for every admissible polygon. This proves both optimality statements.\done

\pg{8. When the quadratic approximation works}
Consider a sequence of pyramids with an interior marked point in each base. The number of sides can vary. In this section we suppress sequence indices.

\boxe{\textbf{Corollary 4.} The following equivalence holds without a bound on the diameters.
\[
 \frac{T}{Ah^2}\longrightarrow1\quad\Longleftrightarrow\quad
 \frac{h}{r}\longrightarrow0 .
\]
If also $h\to0$ and all base diameters are at most a fixed $D>0$, then
\[
 Ah^2-T=O(h^4)\quad\Longleftrightarrow\quad
 r\ge c\text{ eventually, for some }c>0 .
\]}
\prooftext At $x=0$ the two comparison functions have expansions
\[
 L(x)=1-\tfrac34 x^2+O(x^4),\qquad
 H(x)=1-\tfrac16 x^2+O(x^4).
\]
Thus $x\to0$ implies $M\to1$. Conversely, if $x\ge b>0$ along a subsequence then $M<H(x)\le H(b)<1$ there, since $H$ is decreasing.

For the second assertion, the discs of radii $r$ and $D$ bound $B$ from inside and outside, so $\pi/D^2\le A\le\pi/r^2$. If $r\ge c>0$ eventually, then $A$ is bounded and $1-M\le 1-L(x)=O(h^2)$. This gives the required absolute error. Conversely, $Ah^2(1-M)=O(h^4)$ forces $1-M=O(h^2)$ by the lower bound on $A$. The first assertion gives $x\to0$. Since $1-M\ge 1-H(x)$ and $(1-H(x))/x^2\to1/6$, we have $x^2=O(h^2)$, proving the claim.\done

\includegraphics[width=\linewidth]{envelopes.pdf}
\figcap{\textbf{Figure 2.} The two envelopes of the normalized defect. The hollow markers at $x=1$ indicate $L(1)\simeq0.58579$ and $H(1)\simeq0.88016$.}

For example, shrinking a fixed pyramid uniformly to a point leaves $M$ unchanged. Its height tends to zero, yet the relative error stays positive. This is why the distance to the boundary enters the criterion.

\pg{9. Formal verification and reproducibility}
The Lean 4.19.0 development uses Mathlib v4.19.0. Its main statement is Theorem 1 with $n$ counted by supporting lines meeting the base in at least two distinct points. This agrees with the side convention of Section 1. The input type \lean{WinterLaw.Polygon} uses unit normals and positive offsets indexed by a finite nonempty type. It includes boundedness and positivity of the height. Redundant entries are permitted.

\st{Where to inspect the statements}
\begin{itemize}\setlength\itemsep{3pt}
\item \lean{AutoWinter.halfplanes} constructs a cycle from the input. The order and the face formula are checked in \lean{AutoWinter.Cycle.ordered} and \lean{AutoWinter.Cycle.defect_eq}. The construction uses classical choice and is noncomputable.
\item \lean{AutoWinter.input_eq} identifies the value sets. \lean{AutoWinter.optimal_inputs} proves that every admissible value lies strictly between the two bounds and identifies their infimum and supremum. The two approximation statements appear in \lean{AutoWinter.both_limits}.
\item \lean{WinterLaw.Pyramid.relative_iff} and \lean{WinterLaw.Pyramid.absolute_iff} prove the limit criteria using the integral definition of normal mass. The face identity transfers them to polygonal pyramids.
\end{itemize}
Lean uses Lebesgue area in slope coordinates. The differential-geometric interpretation in Section 3.3, the illustrative computations and the bibliographic comparisons are outside the formal claim. The proofs in the text sometimes take a shorter route to the same inequalities.

\st{Reproduction}
From the extracted source project run \lean{python3 anc/restore.py}. Extract the resulting archive and follow \lean{README.md}. Its SHA-256 digest is

{\small\ttfamily 0f346feebf3accd8f97a81575169f6b979df2e3fbf35ec465c6b28956f6c77fc\par}
The project replay compiled 53 proof modules in an empty directory using precompiled dependencies, with \lean{--trust=0} and warnings treated as errors. A separate file printed the final signatures. The axiom reports for 165 distinct declarations use only \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. Separate numerical checks compare the defect and a spherical triangulation in 3,150 cases.

\st{Author and AI contributions}
Daniel Kanaan directed the research. He asked how the local approximation depends on the shape of the base, required sharp bounds for each prescribed number of sides and requested a proof from half-planes through to the face angles. He also requested systematic error searches, comparison with prior work and formal verification.

Under his direction, OpenAI's ChatGPT and Codex developed the mathematical arguments, wrote the Lean proofs and verification scripts, ran the checks, searched the literature and prepared the figures and manuscript. No independent review is claimed.

\newpage\pdfbookmark[1]{References}{refs}
\renewcommand{\refname}{\sffamily\color{ocean}References}
\begingroup\small\raggedright

\endgroup
\end{document}